\documentclass[11pt,letterpaper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{xcolor}
\definecolor{linkink}{HTML}{006660}
\usepackage{hyperref}
\usepackage{enumitem}

\hypersetup{
  pdftitle={Constraint-Reduced Kinetic Positivity Is Not an Entropy Law: An Exact Gaussian Modular-Response Counterexample},
  pdfauthor={Manuel Villegas},
  colorlinks=true,
  linkcolor=linkink,
  citecolor=linkink,
  urlcolor=linkink
}

\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\newtheorem{remark}{Remark}

\DeclareMathOperator{\Tr}{Tr}

\newcommand{\dd}{\mathrm{d}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\SA}{S_A}
\newcommand{\KA}{K_A}
\newcommand{\rhoAB}{\rho_{AB}}

\title{Constraint-Reduced Kinetic Positivity Is Not an Entropy Law:\\
An Exact Gaussian Modular-Response Counterexample}
\author{Manuel Villegas\\ \small Independent researcher}
\date{\normalsize May 2026 \quad / \quad Revised December 2026 \quad / \quad Version 1.2}

\begin{document}
\maketitle

\begin{abstract}
Can a positive kinetic form determine the direction of entropy flow?
The transverse-traceless sector in canonical gravity motivates this question.
We test it in a pair of coupled oscillators prepared in the uncoupled product
vacuum. For any stable, nonzero position coupling, there are two positive
times on the same trajectory with exactly equal retained momentum variance
and opposite signs of the entropy rate. We prove this using time reversal
and recurrence of the normal modes. For a centered two-mode Gaussian state
the rate depends on an interaction-weighted combination of cross-covariances
and on the retained symplectic eigenvalue. More generally, a retained
observable determines the rate exactly when the entropy differential
applied to the interaction term is constant on its level sets, wherever
that differential exists. A lagged kinetic history predicts the rate well
on one simulated trajectory. This motivates studying response kernels
derived from the dynamics.
\end{abstract}

\section{Introduction}

In canonical gravity the unreduced DeWitt form has one negative
direction. The transverse-traceless (TT) directions carry a positive form.
Does the sign of a retained kinetic quantity then determine the sign of
entropy production? The first statement concerns the geometry of allowed
variations. The second concerns the evolution of a state relative to a
chosen subsystem. We test the connection in a model where both the
covariance and the entropy can be calculated exactly.

Let \(A\) be the retained subsystem and \(B\) its complement. Use
\(\hbar=1\), natural logarithms, and extend operators on \(A\) by the
identity on \(B\). For a faithful marginal and whenever the traces and
entropy differentiation are justified, unitary evolution gives
\begin{equation}
  \frac{\dd \SA}{\dd t}
  =
  -\ii \Tr\!\left(\KA[H_{\rm int},\rhoAB]\right),
  \qquad
  \KA=-\log\rho_A,
  \label{eq:modular-identity}
\end{equation}
since \(\dot S_A=-\Tr(\dot\rho_A\log\rho_A)\). The local Hamiltonian on
\(A\) drops out because \([\rho_A,\log\rho_A]=0\), and the local term on
\(B\) vanishes under the partial trace. For a finite-dimensional
entangling-rate formula see Bravyi \cite[Eq.~(4)]{bravyi}. For pure joint
states \(S_A\) is the entanglement entropy. For mixed joint states we
study the marginal entropy. Section~4 derives the oscillator formula
directly from covariances, including the pure-marginal boundary.

Complete instantaneous covariance data suffice in the Gaussian model.
When only kinetic data are available, a history may reveal information
missing from a single value.

\paragraph{Scope.}
The gravitational discussion motivates the conjecture. The technical
result concerns a finite number of Gaussian modes. The two oscillators
do not model a literal TT/non-TT gravitational split. The counterexample
limits any proposed universal law that would have to hold in this
Gaussian setting.

\section{Motivating geometry}

Let \(h_{ij}\) be the metric of a three-dimensional spatial slice \(\Sigma_t\),
\(h=\det(h_{ij})\), and \(\pi^{ij}\) the ADM momentum density. Put
\(\pi=h_{ij}\pi^{ij}\). Up to a positive normalization the kinetic
density in the Hamiltonian constraint is \cite[Eq.~(3.14a)]{adm}
\begin{equation}
  \mathcal T=\frac{1}{\sqrt h}
    \left(\pi_{ij}\pi^{ij}-\tfrac12\pi^2\right).
\end{equation}
The coefficient \(1/2\) belongs to the momentum form. In an orthonormal
frame the corresponding quadratic form on a symmetric matrix \(P\) is
\begin{equation}
  Q_{\rm DW}(P)=\Tr(P^2)-\tfrac12(\Tr P)^2 .
  \label{eq:dewitt-form}
\end{equation}
In coordinates \((P_{11},P_{12},P_{13},P_{22},P_{23},P_{33})\), with
the ordinary Euclidean norm on those six entries, its eigenvalues are
\begin{equation}
  \left\{-\tfrac12,1,1,2,2,2\right\}.
\end{equation}
The negative direction is the pure trace. The tensor contraction
counts each independent off-diagonal entry twice.

The York decomposition writes a perturbation as
\begin{equation}
  \dot h_{ij}
  =
  \frac13\psi h_{ij}
  +
  (\dot h_{ij})^{\rm TT}
  +
  (L_Vh)^{\rm TF}_{ij}.
  \label{eq:york}
\end{equation}
Here the last term is the trace-free part of a Lie derivative and the
TT term is traceless and divergence-free \cite{dewitt,york1972,york1973}.
We restrict the motivation to settings where the gauge choice, boundary
conditions and constraints admit TT representatives for the radiative
variations. On trace-free tensors the trace subtraction vanishes. In
particular the TT velocity \(u=(\dot h)^{\rm TT}\) has squared norm
\begin{equation}
  Q[u]=\int_{\Sigma_t}\sqrt h\,u_{ij}u^{ij}\,\dd^3x\geq0.
  \label{eq:tt-positive}
\end{equation}

Equation \eqref{eq:tt-positive} is the useful geometric fact. It is not,
by itself, a second law. Entropy growth requires a subsystem split, an
interaction, a state, and modular data.

\section{The instantaneous kinetic conjecture}

The conjecture tested here is the instantaneous scalar law
\begin{equation}
  \frac{\dd \SA}{\dd t}
  \stackrel{?}{=}
  \lambda Q_A(t),
  \qquad \lambda>0,
  \label{eq:failed-law}
\end{equation}
where \(Q_A(t)\) is a positive retained-sector kinetic functional. In a
gravitational heuristic \(Q_A\) might be modeled on
\(Q[(\dot h)^{\rm TT}]\). In a finite Gaussian proxy it might be modeled on
momentum variance or local kinetic energy.

We introduce \eqref{eq:failed-law} as a testable conjecture. A single
negative entropy rate contradicts it for positive \(Q_A\). The stronger
question is whether any function \(F\), even one of changing sign, can
satisfy \(\dot S_A(t)=F(Q_A(t))\). To rule this out one must find equal
readings with different rates.

\section{Exact two-oscillator identity}

Consider two coupled harmonic oscillators
\begin{equation}
  H
  =
  \frac12(p_1^2+p_2^2)
  +
  \frac12(\omega_1^2q_1^2+\omega_2^2q_2^2)
  +
  gq_1q_2.
  \label{eq:osc-hamiltonian}
\end{equation}
Oscillator \(1\) is the retained subsystem \(A\), and oscillator \(2\) is
traced out. Work with a Gaussian state with zero first moments. Define the retained covariance entries
\begin{equation}
  a=\langle q_1^2\rangle,\qquad
  b=\frac12\langle\{q_1,p_1\}\rangle,\qquad
  c=\langle p_1^2\rangle,
  \label{eq:abc}
\end{equation}
and cross-covariances
\begin{equation}
  x=\langle q_1q_2\rangle,\qquad
  y=\langle p_1q_2\rangle.
  \label{eq:xy}
\end{equation}
The retained one-mode covariance has symplectic eigenvalue
\begin{equation}
  \nu=\sqrt{ac-b^2}.
  \label{eq:nu}
\end{equation}
The one-mode Gaussian entropy in these units is
\cite[Eqs.~(46)--(47), with vacuum eigenvalue rescaled to \(1/2\)]{gaussianqi}
\begin{equation}
  \SA
  =
  \left(\nu+\frac12\right)\log\left(\nu+\frac12\right)
  -
  \left(\nu-\frac12\right)\log\left(\nu-\frac12\right),
  \label{eq:entropy}
\end{equation}
so for \(\nu>1/2\)
\begin{equation}
  \frac{\dd \SA}{\dd t}
  =
  w(\nu)\dot\nu,
  \qquad
  w(\nu)=
  \log\left(\frac{\nu+1/2}{\nu-1/2}\right).
  \label{eq:chain}
\end{equation}

\begin{proposition}[Exact entropy-rate identity]
For the Hamiltonian \eqref{eq:osc-hamiltonian},
\begin{equation}
  \dot\nu
  =
  \frac{g(bx-ay)}{\nu},
  \label{eq:nudot}
\end{equation}
and therefore, for \(\nu>1/2\),
\begin{equation}
  \frac{\dd \SA}{\dd t}
  =
  \log\left(\frac{\nu+1/2}{\nu-1/2}\right)
  \frac{g(bx-ay)}{\nu}.
  \label{eq:exact-rate}
\end{equation}
At a time \(t_0\) with \(\nu(t_0)=1/2\), the entropy rate is zero.
\end{proposition}

\begin{proof}
Hamilton's equations are
\begin{equation}
  \dot q_1=p_1,\qquad
  \dot p_1=-\omega_1^2q_1-gq_2.
\end{equation}
They imply
\begin{align}
  \dot a &= 2b,\\
  \dot b &= c-\omega_1^2a-gx,\\
  \dot c &= -2\omega_1^2b-2gy.
\end{align}
Differentiate \(\nu^2=ac-b^2\):
\begin{align}
  2\nu\dot\nu
  &=
  c\dot a+a\dot c-2b\dot b\\
  &=
  c(2b)
  +
  a(-2\omega_1^2b-2gy)
  -
  2b(c-\omega_1^2a-gx).
\end{align}
The local terms cancel since
\[
  2bc-2a\omega_1^2b-2bc+2b\omega_1^2a=0.
\]
The remaining terms are
\[
  2\nu\dot\nu=2g(bx-ay),
\]
which gives \eqref{eq:nudot}. Equation \eqref{eq:exact-rate} follows from
\eqref{eq:chain} in the interior. At the boundary, \(\nu\geq1/2\) is
smooth with a minimum at \(t_0\). Thus \(u=\nu-1/2=O((t-t_0)^2)\).
As \(u\downarrow0\), the entropy is \(O(u|\log u|)\), giving
\(S_A(t)=o(|t-t_0|)\) and hence \(\dot S_A(t_0)=0\).
\end{proof}

The reduced determinant also enters the pure-state Gaussian entangling
rate of Kraus et al.\ \cite[pp.~8--9]{kraus}. Here the question is whether
a single retained kinetic reading determines the signed rate.

\begin{remark}
The retained kinetic variance \(c=\langle p_1^2\rangle\) appears in
\(\nu=\sqrt{ac-b^2}\), and hence in the modular spectral factor. It is not the
entropy-current numerator. The transfer term is the interaction-weighted
cross-covariance expression \(g(bx-ay)\).
\end{remark}

\begin{remark}
The factor \(g(bx-ay)\) has the physical form of an imbalance across the
interaction channel. The term \(bx\) combines retained position-momentum
correlation with coordinate cross-correlation, while \(ay\) combines retained
position variance with momentum-coordinate cross-correlation. For a pure
joint state, entanglement changes when the coupling converts these cross-sector correlations
asymmetrically. A local kinetic level alone cannot see that imbalance.
\end{remark}

\section{Equal kinetic values and opposite entropy rates}

Start in the product vacuum of the uncoupled Hamiltonian. Set
\(a_0=1/(2\omega_1)\), \(d_0=1/(2\omega_2)\) and \(c_0=\omega_1/2\).
Assume \(\omega_1,\omega_2>0\) and \(0<|g|<\omega_1\omega_2\), so both
normal-mode frequencies are positive.

\begin{lemma}
There exist \(0<t_1<t_2\) with \(c(t_1)=c(t_2)\) and
\(\dot S_A(t_1)>0>\dot S_A(t_2)\).
\end{lemma}
\begin{proof}
Time reversal flips both momenta and preserves the initial covariance
and Hamiltonian. Hence \(c,\nu\) are even analytic functions. At zero,
\(b=x=y=\dot b=0\) and \(\dot y=-g d_0\) by the equations of motion.
Differentiating \(\dot c\) and \eqref{eq:nudot} gives
\[
 c(t)=c_0+g^2d_0t^2+O(t^4),\qquad
 \nu(t)=\tfrac12+g^2a_0d_0t^2+O(t^4).
\]
For small \(s>0\), both \(\dot c(s)\) and \(\dot S_A(s)\) are positive.
At \(-s\) both signs reverse while \(c(-s)=c(s)\). Choose a small
closed interval \(I\) about \(-s\) with \(\nu>1/2\) and \(\dot S_A<0\)
throughout. Since \(\dot c(-s)<0\), the endpoint values of \(c\)
strictly straddle \(c(s)\) for a sufficiently small interval.

Let \(\Omega_1,\Omega_2\) denote the normal-mode frequencies. There
are integers \(k\to\infty\) for which \(k\Omega_2/\Omega_1\) approaches
integers. For a rational ratio take multiples of the denominator.
Otherwise, among the first \(m+1\) multiples modulo one, two lie in
the same one of \(m\) equal bins. The differences of their indices give
errors at most \(1/m\) and cannot stay bounded. Thus for
\(T=2\pi k/\Omega_1\) both phases return arbitrarily close to zero
modulo \(2\pi\). The normal-mode evolution uses only sines and cosines,
so the translated covariance and its derivative converge uniformly on
\(I\) to their original values. For large such \(T\), the endpoint
inequalities and the negative entropy rate persist on \(T+I\).
Taking \(t_1=s\), continuity gives the desired \(t_2\in T+I\).
\end{proof}

\clearpage
\paragraph{Numerical illustration.}
We evolve the covariance in normal modes at
\(\omega_1=1,\ \omega_2=1.5,\ g=0.3\). The grid has 1,200 equally
spaced times on \([0,30]\). Table~\ref{tab:baseline} omits the first
16 samples when comparing rates near the initial pure marginal.

\begin{table}[h!]
\centering
\begin{tabular}{l r}
\toprule
Quantity & Value\\
\midrule
\(\operatorname{corr}(\dot S_{\rm chain},\dot S_{\rm finite\ diff})\) & \(+0.999999\)\\
\(\operatorname{corr}(\dot S_{\rm chain},\dot S_{\rm closed})\) & \(+1.000000\)\\
\(\max|\dot S_{\rm chain}-\dot S_{\rm closed}|\) & \(8.674\times10^{-17}\)\\
\(\max|\dot\nu_{\rm chain}-\dot\nu_{\rm closed}|\) & \(1.561\times10^{-17}\)\\
\(\operatorname{corr}(\dot S,\langle p_1^2\rangle-\langle p_1^2\rangle_0)\) & \(+0.071595\)\\
\bottomrule
\end{tabular}
\caption{Baseline verification of the closed-form entropy-rate identity.}
\label{tab:baseline}
\end{table}

Table~\ref{tab:counterexample} shows a near match on this grid. The
printed times are rounded after evaluating the observables. The two
kinetic values differ slightly, so the table alone cannot rule out an
arbitrary function of \(c\). The lemma supplies the exact equality.

\begin{table}[htbp]
\centering
\begin{tabular}{r r r r r}
\toprule
\(t\) & \(\langle p_1^2\rangle-\langle p_1^2\rangle_0\) & \(\dot S_A\) & \(S_A\) & \(\nu\)\\
\midrule
7.1309  & \(-0.000545792734\) & \(-0.044104654661\) & \(+0.014098926985\) & \(+0.501946663550\)\\
21.3928 & \(-0.000545850293\) & \(+0.011566873356\) & \(+0.053521997843\) & \(+0.509444442504\)\\
\bottomrule
\end{tabular}
\caption{Nearly equal kinetic values and opposite entropy-rate signs. The
kinetic gap is \(5.756\times10^{-8}\), while the entropy-rate gap is
\(5.567\times10^{-2}\).}
\label{tab:counterexample}
\end{table}

The proof applies separately to every stable coupled case in
Table~\ref{tab:sweep}. The correlations summarize one trajectory in
each case and depend on the time grid.

\begin{table}[htbp]
\centering
\begin{tabular}{r r r r r r}
\toprule
\(\omega_1\) & \(\omega_2\) & \(g\) &
\(\operatorname{corr}(\dot S,c-c_0)\) &
\(\operatorname{corr}(\dot S,g(bx-ay))\) &
\(\max|\dot S-\dot S_{\rm closed}|\)\\
\midrule
1.00 & 1.50 & 0.30 & \(+0.072\) & \(+0.992\) & \(8.67\times10^{-17}\)\\
1.00 & 1.20 & 0.20 & \(+0.158\) & \(+0.993\) & \(1.06\times10^{-16}\)\\
0.80 & 1.70 & 0.25 & \(+0.057\) & \(+0.992\) & \(6.25\times10^{-17}\)\\
1.40 & 2.00 & 0.40 & \(+0.004\) & \(+0.993\) & \(9.71\times10^{-17}\)\\
\bottomrule
\end{tabular}
\caption{Parameter sweep. The rate identity holds to numerical precision.
The kinetic correlation varies with the oscillator parameters.}
\label{tab:sweep}
\end{table}

\section{Why lagged kinetic histories can still fit}

A causal ridge regression using a finite history of
\(\langle p_1^2\rangle\) predicts \(\dot S_A\) well in this two-oscillator
system. For a lag window of four time units, the fitted kinetic-history model
gives test \(R^2\simeq0.982\). Each input uses the current value and
160 earlier readings. The first 70\% of the resulting windows form the
training set and the remainder the test set. Features are standardized
on the training set and the ridge penalty is one. This is a chronological
split on a single deterministic trajectory. Adjacent windows overlap.

This does not rescue the instantaneous kinetic conjecture. A finite history
of one observable in a low-dimensional deterministic system can act as a
state-reconstruction signal. The fitted history contains information about
phase, frequency, and hidden covariances. The kernel is therefore diagnostic,
not fundamental. To become a law it would have to be derived from the
Hamiltonian, the covariance dynamics, or the modular Hamiltonian.

The acceptable successor to \eqref{eq:failed-law} is a response relation
\begin{equation}
  \frac{\dd \SA}{\dd t}(t)
  \stackrel{?}{=}
  \int_0^t
  \mathcal{K}_A(t,t')Q_A(t')\,\dd t'
  +
  \hbox{modular/boundary terms},
  \label{eq:response}
\end{equation}
with \(\mathcal{K}_A\) derived rather than fitted freely. Equation
\eqref{eq:exact-rate} is the finite-dimensional model of what such a derived
kernel must reduce to.

This is the natural place to use existing response and projection-operator
technology rather than invent a new formalism. Linear response theory expresses
transport coefficients through time-correlation functions, while the
Nakajima--Zwanzig and Mori--Zwanzig projection methods derive memory kernels
for reduced variables \cite{kubo1957,nakajima1958,zwanzig1960,mori1965}. In
the present problem, the relevant reduced variable is not merely a kinetic
scalar but the modular entropy rate itself. A successful kernel derivation
should therefore begin from the covariance equations or the modular
Hamiltonian and recover \eqref{eq:exact-rate} in the two-oscillator limit.

\section{General Gaussian block statement}

Order the canonical variables of finitely many modes as \(R=(R_A,R_B)\),
with symplectic form \(\Omega=\Omega_A\oplus\Omega_B\). Write the
covariance and the Hamiltonian with real symmetric \(G\) as
\begin{equation}
  \Sigma=
  \begin{pmatrix}
    \Sigma_A & \Sigma_{AB}\\
    \Sigma_{BA} & \Sigma_B
  \end{pmatrix},
  \qquad
  H=\frac12R^TGR.
\end{equation}
The covariance evolves as
\begin{equation}
  \dot\Sigma=L\Sigma+\Sigma L^T,
  \qquad L=\Omega G.
\end{equation}
Block-decompose
\[
  L=
  \begin{pmatrix}
    L_{AA} & L_{AB}\\
    L_{BA} & L_{BB}
  \end{pmatrix}.
\]
Then
\begin{equation}
  \dot\Sigma_A
  =
  L_{AA}\Sigma_A+\Sigma_A L_{AA}^T
  +
  L_{AB}\Sigma_{BA}+\Sigma_{AB}L_{AB}^T.
  \label{eq:block}
\end{equation}

\begin{proposition}[Gaussian block obstruction]
Fix the Hamiltonian and a family of Gaussian states in which all retained
symplectic eigenvalues exceed \(1/2\). Let \(S\) denote the Gaussian
entropy as a function of the retained covariance. Then
\[
 \dot S_A= D S_{\Sigma_A}[X],\qquad
 X=L_{AB}\Sigma_{BA}+\Sigma_{AB}L_{AB}^T .
\]
A scalar \(Q\) determines the rate on this family if and only if
\(D S_{\Sigma_A}[X]\) is constant on each level set of \(Q\).
\end{proposition}

\begin{proof}
The entropy is smooth in this interior. For example, the sum of the
one-mode entropies is a spectral trace of a locally analytic function of
\(\mathrm{i}\Omega_A\Sigma_A\), with the entropy function extended
evenly to its negative eigenvalues and the trace divided by two.
Since \(L_{AA}=\Omega_A G_{AA}\) with \(G_{AA}\) symmetric,
\(e^{tL_{AA}}\) is symplectic. Congruence by this matrix preserves the
retained symplectic eigenvalues, so the entropy differential annihilates
the local part of \eqref{eq:block}. Linearity gives the displayed
formula. A rate of the form \(F(Q)\) is constant on each level set.
Conversely, when this constancy holds, define \(F(q)\) to be the common
rate of states with \(Q=q\) for each attained \(q\).
\end{proof}

Different interaction blocks can have the same contraction with the
entropy differential. For a concrete obstruction, fix \(g\ne0\) in
\eqref{eq:osc-hamiltonian} and take the two normalized pure states
\[
 \psi_\pm(q_1,q_2)=\pi^{-1/2}
    \exp\!\left[-(q_1^2+q_2^2)/2\ \pm\ii\kappa q_1q_2\right],
 \qquad \kappa>0.
\]
Their position distributions agree. Applying \(p_1=-\ii\partial_{q_1}\)
gives \(p_1\psi_\pm=(\ii q_1\pm\kappa q_2)\psi_\pm\). Thus both states
have \(a=1/2,\ b=x=0,\ c=(1+\kappa^2)/2\), but \(y=\pm\kappa/2\).
Their entire retained covariances agree, while \(g(bx-ay)=\mp g\kappa/4\).
By \eqref{eq:exact-rate} the rates are nonzero and opposite. This
rules out every function of the retained covariance alone on a family
containing this pair.

This is the Gaussian version of the modular identity
\eqref{eq:modular-identity}. In both languages, the rate is controlled by the
interaction across the retained/traced split and by the retained state's
modular structure.

\section{Return to geometric entropy laws}

The DeWitt/York positivity statement remains valuable. It says that after
constraint reduction the radiative gravitational directions carry a positive
kinetic form. But positivity is only a candidate source sign. It does not
choose a Hilbert-space factorization, compute the modular Hamiltonian, define
the interaction with traced degrees of freedom, or determine a memory kernel.

A gravitational version of the response program would need the following data:
\begin{enumerate}[label=(\roman*)]
  \item a precise algebraic or Hilbert-space split between retained and traced
  degrees of freedom;
  \item the interaction across that split;
  \item the modular Hamiltonian or modular flow of the retained algebra;
  \item a causal response kernel reducing to the exact Gaussian block formula
  in finite-dimensional limits;
  \item only then, an inequality or sign constraint involving the reduced
  DeWitt kinetic form.
\end{enumerate}

This ordering prevents the geometric fact from being asked to do dynamical
work it cannot do alone.

\section{Conclusion}

A single retained momentum variance can occur twice on one stable
two-oscillator trajectory with opposite entropy-rate signs. Across
Gaussian inputs even the full retained covariance can coincide at
opposite rates. In both cases the missing information is the part of the
interaction term seen by the entropy differential. Positivity of a kinetic
form cannot supply this information.

The fitted history suggests a further question. Can a response kernel
derived from the covariance equations recover the rate from restricted
observations? The present calculation leaves this question open, as
well as its extension to oscillator chains and field-theoretic
bipartitions such as those considered in \cite{calabresecardy}.

\clearpage
\appendix

\section{Reproducibility}

The \texttt{anc} directory contains three Python scripts. Run them with
NumPy installed. All computations are deterministic, and the reported
residuals are subject to floating-point roundoff.
\begin{itemize}[leftmargin=*,nosep]
\item \texttt{response\_kernel.py} evolves the covariance and fits the ridge models.
\item \texttt{parameter\_sweep.py} repeats the rate check at different couplings.
\item \texttt{counterexample\_pair.py} searches the sampled times for a near match.
\end{itemize}

\paragraph{Revision and disclosure.}
Version 1.2 adds the exact positive-time argument in Section~5, states
the level-set condition in Section~7 and clarifies the ADM convention
and the pure-marginal limit. OpenAI Codex assisted with this revision,
including the proofs, literature checks, typesetting and numerical
verification. The computations illustrate the analysis.

\section{Relation to the fourteen-dimensional motivation}

The argument in the main text does not depend on any particular unification
proposal. One possible source of the heuristic is the generic bundle whose
base is four-dimensional spacetime and whose fiber consists of symmetric
bilinear forms on the tangent space. Since a symmetric \(4\times4\) matrix has
ten independent components, this construction has total dimension \(4+10=14\).
Related observer-bundle language appears, for example, in Weinstein's
Geometric Unity draft \cite{weinstein}. Such pictures can motivate asking
whether kinetic geometry on reduced metric directions carries an arrow-of-time
law.

The calculations in this paper do not use the fourteen-dimensional machinery.
Its role here is motivational only, not evidentiary. The technical checkpoint
is lower-level and model-independent: any proposed geometric entropy law must
reproduce the modular identity \eqref{eq:modular-identity}, and in Gaussian
limits it must reproduce the block formula \eqref{eq:block}.

\end{document}